\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[margin=30mm,top=27mm,bottom=28mm,headheight=15pt,headsep=6mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[sc]{mathpazo}
\usepackage{amsmath,amssymb,amsthm,microtype,booktabs,fancyhdr,xcolor}
\usepackage[unicode=true,colorlinks=true,bookmarksopen=true]{hyperref}
\definecolor{charcoal}{HTML}{242424}
\definecolor{slate}{HTML}{494949}
\hypersetup{pdftitle={Polytopes whose facets are products of two simplices},
 pdfauthor={Mack Grenfell},
 pdfsubject={Equifacetted polytopes, sections and Kalai's face conjecture},
 linkcolor=charcoal,citecolor=charcoal,urlcolor=charcoal}
\fancypagestyle{first}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\newtheoremstyle{paper}{8pt}{8pt}{\itshape}{}{\color{charcoal}\bfseries}{.}{.5em}{}
\theoremstyle{paper}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\R}{\mathbb R}
\newcommand{\co}{\operatorname{conv}}

\newcommand{\dto}[1]{\href{https://doi.org/#1}{doi #1}}
\newcommand{\pr}{\mathbin{\times}}
\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}{-2.4ex plus -.4ex minus -.2ex}{1.1ex plus .2ex}{\normalfont\large\bfseries\color{charcoal}}}
\makeatother
\begin{document}
\thispagestyle{first}
\begingroup\setlength{\parindent}{0pt}
{\fontsize{23}{27}\selectfont\bfseries Polytopes whose facets are products of two simplices\par}
\vspace{8pt}
{\large Mack Grenfell\hfill{\normalsize 28 December 2026}\par}
\endgroup\vspace{11pt}
\noindent
\begingroup\small\textbf{Abstract.}
We determine which products of two positive-dimensional simplices occur
as the common facet type of a convex polytope. Apart from the square,
the two dimensions must differ by one, and each such pair occurs even
with central symmetry. This settles a conjecture of Castillo,
Pineda-Villavicencio and Samper, who proved the case where one factor
is a segment. We also show that a polytope whose facets are products
of two simplices of dimensions at least two, possibly varying, is a
hyperplane section of a simplicial polytope, unique up to a projectivity
fixing the section. If such a $d$-polytope is centrally symmetric, it has
more than $35\cdot3^{d-3}$ nonempty faces, which exceeds the bound $3^d$
conjectured by Kalai. We give a version for more
factors and a counting inequality for sections meeting every open facet.\par\endgroup

\section{Two questions about facets}
Throughout, polytopes are real and convex. A product as a face type
means a combinatorial product. We write $\Delta_p$ for a $p$-simplex
and $N(P)$ for the number of nonempty faces, including $P$.
A polytope is \emph{equifacetted} if all its facets have the same
combinatorial type. Perles and Shephard \cite{PS} asked which polytopes
can occur as such a common type. They call the others \emph{nonfacets}.

\begin{theorem}\label{thm:equifacetted}
Let $p\ge q\ge1$. There exists a $(p+q+1)$-polytope all of whose
facets are $\Delta_p\pr\Delta_q$ if and only if
\[
                     p=q=1\qquad\text{or}\qquad p=q+1.
\]
Every allowed type occurs on a centrally symmetric polytope.
\end{theorem}

Castillo, Pineda-Villavicencio and Samper \cite[Theorem 1.4]{CPS}
proved nonexistence for $q=1$ and $p\ge3$, and we rely on their preprint for that
case. They conjectured nonexistence whenever $p>q+1$
\cite[Conjecture 1.5]{CPS}. We prove the remaining cases $q\ge2$ of the conjecture and
nonexistence for $p=q\ge2$. Existence without symmetry is due to Perles and Shephard
\cite[(7)(ii)]{PS}: every facet of $\Delta_p\pr\Delta_p$ is
$\Delta_p\pr\Delta_{p-1}$. The theorem classifies the possible common
facet types. Many different polytopes may realize one type. We give two
proofs of nonexistence for $q\ge2$. One uses Theorem~\ref{thm:lift2}. The other
(Proposition~\ref{prop:volume}) needs only Lemmas~\ref{lem:color}
and~\ref{lem:scales} and a computation of a volume.

The second question concerns Kalai's conjecture \cite{Kalai} that
$N(P)\ge3^d$ for every centrally symmetric $d$-polytope $P$. This is known
for $d\le4$ \cite{SWZ}, for $d=5$ \cite{Five} and for simplicial and simple polytopes
\cite{Stanley}, among other classes.

\begin{theorem}\label{thm:kalai}
Let $P$ be a centrally symmetric $d$-polytope, $d\ge5$. Suppose each
facet is a product of two simplices, each of dimension at least two.
The dimensions may vary. Then
\[
                  N(P)\ \ge\ 35\cdot3^{d-3}+1\ >\ 3^d .
\]
The same conclusion holds under the corresponding assumption on the polar.
\end{theorem}

By Theorem~\ref{thm:equifacetted} there is no such polytope for $d=5$, where
every facet would be $\Delta_2\pr\Delta_2$. The centrally symmetric polytopes of
Theorem~\ref{thm:equifacetted} are examples for every even $d\ge6$.

A hyperplane that misses the vertices of a simplicial polytope cuts
each crossed facet in a product of two simplices, allowing points as
factors \cite[following Conjecture 1.5]{CPS}. We prove a converse under
the two lower bounds on the factor dimensions.

\begin{theorem}\label{thm:lift2}
Suppose $P$ is a $d$-polytope whose facets are products of two
simplices of dimensions at least two. Then $P$ is affinely isomorphic
to a hyperplane section of a simplicial $(d+1)$-polytope $T$. The
hyperplane misses all vertices and every facet of $T$ has at least
three vertices on each side. If $P$ is centrally symmetric, the
central inversion extends to an affine involution of $T$.
\end{theorem}

For products with interval factors we give an exact geometric test
in Section~\ref{sec:equifacetted}. The lifting argument works for any
fixed number of factors with compatible coordinates. We give it once
in that generality. Its central step is a connectivity argument on
the graph of the polar that forces a family of local supporting
inequalities to hold globally.

Theorem~\ref{thm:kalai} uses the fixed space of the lifted involution.
It can have positive dimension, so the centrally symmetric simplicial
bound of Stanley \cite{Stanley} alone would not suffice. Section~\ref{sec:trace}
uses the same face ring method to obtain a bound with the appropriate
dependence on that dimension. In Section~\ref{sec:sections} we give
a separate inequality for sections of arbitrary codimension under
an open-facet hypothesis.

\section{Coordinates for products of simplices}\label{sec:coordinates}
Let $P$ have dimension $d\ge4$. Fix $r\ge2$. We will use the
following two conditions.
\begin{enumerate}
\item The edges have $r$ colors. Each facet $F$ is a product
$\prod_{a=1}^r\Delta_{p_{a,F}}$ with $p_{a,F}\ge1$, with its
edges in factor $a$ colored $a$.
\item Positive numbers $\rho_v$ on the vertices give vectors
$Y_v=\rho_v(v,1)\in W=\R^d\oplus\R$ satisfying
\begin{equation}\label{eq:parallel}
                Y_v+Y_x=Y_w+Y_y
\end{equation}
on every quadrilateral with consecutive vertices $v,w,x,y$.
\end{enumerate}
The second condition concerns the given realization. Translating $P$
preserves it since translation acts linearly on homogeneous columns.

\begin{lemma}\label{lem:color}
If every facet is a product of two positive-dimensional simplices,
the first condition holds for $r=2$, uniquely up to exchanging colors.
\end{lemma}
\begin{proof}
Within one facet the two factor classes of edges are intrinsic. At
any vertex, a pair in the same class spans a triangle, a pair in
different classes a quadrilateral. This determines all colors at
that vertex from a single edge color, then throughout the facet by
connectivity. The same rule holds on every ridge, with just one
class if it is a simplex. Thus a coloring on a facet extends uniquely
to any adjacent facet in agreement on their ridge.

Follow a cycle of adjacent facets around a common $(d-3)$-face.
That face contains an edge whose color does not change. Hence the
propagated coloring returns to the initial coloring. These cycles
bound the two-cells of the polar boundary. Its two-skeleton is
simply connected, since the boundary is a sphere of dimension at
least three and the higher cells do not change the fundamental group.
Propagation is therefore independent of path. Finally the facets
through each edge are connected by adjacencies through that edge,
so the assignment defines a coloring of the edges of $P$.
\end{proof}

\begin{lemma}\label{lem:scales}
Suppose every facet is a product of two positive-dimensional simplices.
Within each facet the second condition holds, uniquely up to a
common multiplier. Global scales exist exactly when the scales from
adjacent facets are proportional on every simplex ridge. In particular,
they exist when both factor dimensions in every facet are at least two.
\end{lemma}

\begin{proof}
Within one facet $F=\Delta_p\pr\Delta_q$, index vertices by pairs
$(i,j)$ of factor vertices. On the $(p+q+1)$-dimensional span of the
homogeneous columns take the homogeneous slack forms of the $p+q+2$
facets of $F$, oriented nonnegatively. Their common kernel is zero
since they define a pointed cone there. The forms have a unique
linear dependence up to scale. At vertex $(i,j)$ just the $i$th and
$j$th forms of the respective families are positive. Evaluation
shows that the coefficients of the dependence are nonzero, with
opposite signs on the two families. Indeed any zero coefficient would
force all the others to vanish. Rescale the forms positively to make
the sum in one family equal to the sum in the other. Divide each
homogeneous vertex column by that common value at the column.
The slack coordinates are now $(e_i,e_j)$, giving
\eqref{eq:parallel} by injectivity.

A quadrilateral has homogeneous rank three, so its equation fixes all
four scale ratios. Every edge within $F$ belongs to such a quadrilateral,
which proves uniqueness. Thus on any ridge that is itself a product of
two positive-dimensional simplices the induced scales are proportional.
This leaves only simplex ridges to check.

Once all ridge checks hold, each oriented edge has a well-defined
endpoint scale ratio independent of its containing facet, again using
connectivity through that edge. Around each two-face these ratios have
product one by the construction within a facet. Simple connectivity
of the boundary gives global scales by multiplying along edge paths.
The converse follows from local uniqueness.
\end{proof}

One can sometimes certify the scale condition using only the face
lattice. List all simplex ridges. Remove one from the list whenever at
least two of its own facets belong to no other still-listed ridge.
If this empties the list, the scale condition holds. Indeed, for such
a facet $D$ of the ridge $R$, traverse the cycle around $D$ by the
route avoiding $R$. All other intervening ridges have already passed
the check, so the two systems on $R$ are proportional on $D$. Two
different such $D$ cover the vertices of $R$ and intersect, proving
proportionality on the whole ridge.

\section{The lifting theorem}\label{sec:lift}
Translate an interior point of $P$ to zero. A polytope with an interior
origin has polar $P^\circ=\{\xi:\xi(v)\le1\ \text{for all vertices }v\}$.
Polarity reverses face order. The following includes Theorem~\ref{thm:lift2}
by Lemmas~\ref{lem:color} and~\ref{lem:scales}.

\begin{theorem}\label{thm:liftr}
Under the two conditions of Section~\ref{sec:coordinates}, there is
a simplicial polytope $T$ of dimension $D=d+r-1$ with $r$ vertex
colors and a codimension-$(r-1)$ section affinely isomorphic to $P$.
Each facet of $T$ has $p_{a,F}+1$ vertices of color $a$, where $F$
is its corresponding facet of $P$. Every facet occurs. The nonempty
proper faces of $P$ correspond to boundary simplices of $T$ using all
colors.

For $r=2$ the section hyperplane separates the two colors strictly.
If $P$ is centrally symmetric and inversion permutes its edge colors,
the inversion extends to an affine involution of $T$ whose fixed space
has dimension one less than the number of color orbits.
\end{theorem}

\begin{proof}
\textit{Splitting the vertex vectors.}
For each $a$ keep the differences $Y_w-Y_v$ on oriented edges $vw$
of color $a$ and put zero on all other edges. These differences sum
to zero around every two-face. This follows from monochromaticity on
triangles and from \eqref{eq:parallel} on quadrilaterals. Simple
connectivity therefore gives a vector potential for each color. Choose
its additive constant so that the vertex average of each potential is
$1/r$ times the vertex average of $Y$. The sum of the potentials is $Y$
since it has the right differences and average.

Write $U_a$ for the set of components of the graph obtained by
deleting all edges of color $a$, and $i_a(v)$ for the component of $v$.
The $a$th potential is constant on each such component, giving
\begin{equation}\label{eq:decomp}
                          Y_v=\sum_{a=1}^r A_{a,i_a(v)} .
\end{equation}
A tuple $(i_a(v))_a$ determines the vertex since the vector $Y_v$
does. Call these tuples \emph{occupied}. The tuples on any facet $F$
form a full product $\prod_a I_{a,F}$ for certain $I_{a,F}\subseteq U_a$
of size $p_{a,F}+1$. Indeed the index $i_a(v)$ stays fixed on varying
all other factors, and two vertices differing only in factor $a$ have
distinct tuples.

\smallskip\noindent
\textit{Heights on the polar boundary.}
For $\xi\in(\R^d)^*$ put $f_\xi(x,t)=t-\xi(x)$. At the vertex $\xi_F$
of $P^\circ$ dual to $F$, we have $f_{\xi_F}(Y_v)\ge0$, with equality
precisely for $v\in F$. Varying one factor at a time in
\eqref{eq:decomp} gives numbers $s_{a,F}$ such that
\[
 f_{\xi_F}(A_{a,i})=s_{a,F}\quad(i\in I_{a,F}),\qquad
                  \sum_a s_{a,F}=0 .
\]

Lift every polar vertex to $\widehat\xi_F=(\xi_F,s_F)$ in the
$D$-dimensional space
\[
                  E=(\R^d)^*\oplus\{s\in\R^r:\textstyle\sum_a s_a=0\}.
\]
On each facet of $P^\circ$ the heights are affine, since that facet
is dual to a vertex $v$ and the indices $i_a(v)$ supply the formulas
throughout. In particular every polygon of $P^\circ$ lifts to an
affine copy of itself.

\smallskip\noindent
\textit{Completing a pair of edges to a polygon.}
Keep the edges of the graph of $P^\circ$ between its lifted vertices.
We claim that any two edges through one vertex belong to a convex
polygon in this graph. The polygon need not be a face. At $\xi_F$
the two edges correspond to two facets of $F$. When these meet,
their intersection is a ridge of $F$ by simplicity, and duality gives
a polygon of $P^\circ$ as desired.

Two disjoint facets of $F$ arise only by taking the two endpoints
of an interval factor, say $a$. Across either of these ridges of $P$
the next facet again has an interval factor of color $a$. Indeed
the ridge uses all colors except $a$, so only that factor can have
been dropped. Also the sets $I_b=I_{b,F}$ for every $b\ne a$ are
unchanged across the ridge, since their full sets of indices appear
on the ridge itself. Continuing through opposite endpoints gives
a cycle in the polar graph. More explicitly, the edges dual to ridges
omitting color $a$ give each incident vertex degree two, so every
component containing an edge is a cycle.

Choose $i_0(b)\in I_b$ for each $b\ne a$. All vertices $\xi$ on this
cycle satisfy
\begin{equation}\label{eq:plane}
 f_\xi(A_{b,i}-A_{b,i_0(b)})=0
 \qquad(b\ne a,\ i\in I_b\setminus\{i_0(b)\}).
\end{equation}
There are $d-2$ independent equations. Indeed the differences are
the differences of homogeneous columns along the $d-2$ edges from
one vertex in the product ridge. These columns together with the
initial column are independent, because the original edge directions
are independent at a simple vertex of the ridge.
 Hence the differences
are independent, and their spatial components remain independent
since $f_{\xi_F}$ vanishes on all of them but has value one at $(0,1)$.

Thus \eqref{eq:plane} defines a plane. Its section of $P^\circ$ is
two-dimensional since three consecutive vertices are not collinear.
Each cycle edge is an edge of this section, being an edge of $P^\circ$
contained in the plane. The cycle therefore exhausts the boundary
of the section polygon. The heights $s_b$ for $b\ne a$ are affine
on this cycle by the fixed indices $i_0(b)$. So is $s_a=-\sum_{b\ne a}s_b$.
This proves the polygon claim also for the exceptional pair.

\smallskip\noindent
\textit{Connectivity and supporting inequalities.}
For any affine functional on $E$, the lifted vertices in a closed
sublevel set induce a connected graph whenever nonempty. First take
a functional with distinct values and insert vertices in increasing
order. Any two earlier neighbors of a new vertex are already connected.
On the polygon just proved to exist, the new vertex is higher than
both its polygon neighbors and hence uniquely highest. The rest of the
polygon supplies a path through earlier vertices. No insertion can
therefore merge components, and the final graph is connected.
Perturbing the functional and threshold slightly to preserve the chosen
vertex subset gives the assertion with ties.

Fix $a$ and $i\in U_a$. The affine functional
\[
                         f_\xi(A_{a,i})-s_a
\]
vanishes at each lifted vertex with $i\in I_{a,F}$. At every adjacent
vertex outside this nonempty set its value is positive. Indeed suppose
$F,G$ share a ridge with $i\in I_{a,F}\setminus I_{a,G}$. Take an
occupied tuple on that ridge and change its $a$th index to $i$.
This gives a vertex $v$ of $F$ outside $G$. At $\widehat\xi_G$ the
displayed functional equals $f_{\xi_G}(Y_v)>0$ since all unchanged
indices still belong to the corresponding sets for $G$.
Connectivity of the sublevel graph at zero now proves positivity
at \emph{every} lifted vertex outside the set.

\smallskip\noindent
\textit{A simple polytope above the polar.}
Define
\[
             Q=\{(\xi,s)\in E: f_\xi(A_{a,i})\ge s_a
                              \quad(a=1,\ldots,r,\ i\in U_a)\}.
\]
It projects onto $P^\circ$. All polar vertices lift into $Q$, and
summing inequalities over each occupied tuple gives the polar
inequalities. The analogous sum for an unoccupied tuple is strictly
positive on $P^\circ$, since simultaneous equality at a lifted
vertex would put that tuple in its full product of indices.

The projection is bounded, and the coordinates $s_a$ are bounded
above with fixed sum. Thus $Q$ is bounded. At $\xi=0$ each sum over
a tuple is strictly positive, by positivity of the scales for occupied
tuples and the preceding argument otherwise. Hence
$\sum_a\min_{i\in U_a}f_0(A_{a,i})>0$, so there is a choice of $s$
making all inequalities strict there. This proves $\dim Q=D$.

Call a face of $Q$ mixed if at least one constraint of each color
is tight on it. A tuple of simultaneous tight constraints is necessarily
occupied. It defines a face of $Q$ projecting affinely and bijectively
onto the facet of $P^\circ$ dual to that tuple's vertex. Indeed over
the entire facet the sum of the slacks is zero, so every slack in
the tuple vanishes and all heights are fixed. Passing to subfaces
gives a bijection between nonempty mixed faces of $Q$ and nonempty
proper faces of $P^\circ$.

In particular all mixed vertices of $Q$ are the lifted vertices
$\widehat\xi_F$. Each has exactly $\sum_a(p_{a,F}+1)=D$ tight
constraints. These are independent at a vertex, so it is simple.
All its neighbors are still mixed since an incident edge drops just
one constraint and each color occurs at least twice. By connectivity
every vertex of $Q$ is mixed. Every displayed constraint occurs at
some lifted vertex, so each defines a facet of $Q$.

\smallskip\noindent
\textit{Symmetry and polarity.}
In the centrally symmetric case use the center of $P$ as origin.
Average the chosen scales with their antipodal images, preserving
positivity and \eqref{eq:parallel}. With $J(x,t)=(-x,t)$ this gives
$Y_{-v}=JY_v$. If $\pi$ is the induced color permutation, the centering
of the potentials gives
$A_{\pi(a),i_{\pi(a)}(-v)}=J A_{a,i_a(v)}$
by uniqueness. Hence $Q$ is invariant under
$(\xi,s)\mapsto(-\xi,\pi s)$.

Translate an interior point of $Q$ over $0$ to the origin, choosing
it fixed by the involution when present, and let $T$ be its polar.
It is simplicial. Color the vertices by the corresponding constraints
of $Q$. In the dual space, intersecting $T$ with the subspace
of functionals on $\xi$ alone gives $P$, by the defining inequalities
of polarity and the projection onto $P^\circ$. For $r=2$ the two
colors lie strictly on opposite sides, since the restricted coordinate
forms $s_1,s_2$ have opposite signs on the one-dimensional vertical
space. In general the mixed-face bijection on the two polars gives
the claimed correspondence, and the exact tight constraints give
the facet color sizes. The fixed vectors of the involution on $E$
have $\xi=0$ and heights constant on color orbits with sum zero.
The dual involution has the same fixed-space dimension.
\end{proof}

\section{Which products can be a common facet type?}\label{sec:equifacetted}

The lift gives an exact section description when both factor
dimensions are at least two. We first record the geometric criterion
when intervals are allowed.

\begin{corollary}\label{cor:criterion}
Let $d\ge4$ and suppose every facet of $P$ is a product of two
positive-dimensional simplices. Then $P$ is affinely isomorphic to
a hyperplane section of a simplicial $(d+1)$-polytope, with the
hyperplane missing all vertices, if and only if the scales in
\eqref{eq:parallel} exist. If they exist, one can require the
hyperplane to meet the relative interior of every facet.
\end{corollary}

\begin{proof}
Sufficiency follows from Lemma~\ref{lem:color} and
Theorem~\ref{thm:liftr}. For necessity let $\ell=0$ be the cutting
affine equation. Scale the homogeneous column of each vertex $x$
of the simplicial polytope by $1/|\ell(x)|$. A vertex of the section
comes from a crossing edge. The sum of its two scaled endpoint
columns is a positive homogeneous representative of that vertex.
Every quadrilateral of the section comes from a tetrahedron with two
vertices of each sign. Its four crossing edges give precisely
\eqref{eq:parallel}, by adding the four endpoint columns in two
different orders. Here one recovers a crossed face from a section
face by taking the smallest containing face at a relative interior
point, and the dimension drops by one since no vertex is on the
hyperplane.
\end{proof}

In this criterion the ambient simplicial polytope is determined up
to a projectivity fixing the section pointwise, even if the original
description only specifies a cut avoiding the vertices.

\begin{proposition}\label{prop:unique}
In Corollary~\ref{cor:criterion}, consider section representations
by hyperplanes missing all vertices. Every ambient facet is crossed,
with at least two vertices on each side. Any two such representations,
with sections affinely identified with $P$, are projectively equivalent
by a map fixing $P$ pointwise.
\end{proposition}

\begin{proof}
Any crossed facet has at least two vertices on each side since its
section is a product of two positive-dimensional simplices. Dropping
one vertex therefore leaves a crossed ridge. Connectedness of facet
adjacency shows that every facet is crossed.

The two signs of the cutting form induce the two edge colors on $P$,
by the sign of the endpoint that changes along a section edge.
Orient the two representations so these colors agree, using
Lemma~\ref{lem:color}. Each ambient vertex on the first side corresponds
to a component of the graph obtained by deleting edges of the first
color. Indeed the section vertices with that endpoint are connected
within each incident ambient facet, and across successive facets at
the endpoint the common ridge still has a vertex on the opposite
side. All ambient vertices occur, and the same holds for the second
color.

Use homogeneous coordinates $(w,t)\in W\oplus\R$ with the section
at $t=0$. Represent the ambient vertices by $(A_i,1)$ and $(B_j,-1)$,
indexing them by the components just identified. Their sums at occupied
pairs give the scaled vertex columns of $P$. By Lemma~\ref{lem:scales}
and connectivity these columns are unique up to a common positive
factor. Hence in the second representation
$A'_i+B'_j=\lambda(A_i+B_j)$ at every occupied pair, for fixed
$\lambda>0$. The bipartite graph of occupied pairs is connected since
successive vertices along an edge path in $P$ give pairs sharing an
index. Thus $A'_i=\lambda A_i+b$ and $B'_j=\lambda B_j-b$ for one
$b\in W$. Consider $(w,t)\mapsto(\lambda w+tb,t)$.
It takes the positive vertex rays to the corresponding positive rays,
hence induces a projectivity on the whole polytope.
\end{proof}

\begin{lemma}\label{lem:constant}
Let a hyperplane through the interior of a simplicial polytope
separate its vertices into red and blue, with no vertex on it.
The numbers of red and blue vertices per facet cannot both be
constant and positive.
\end{lemma}

\begin{proof}
The subcomplex induced by the red vertices is contractible. In fact
the open red side of the boundary is an open hemisphere under radial
projection from an interior point on the hyperplane. It retracts by
a deformation onto the red subcomplex. On each simplex discard the
blue barycentric coordinates, renormalize the red ones and interpolate
linearly to the result. This is well defined across common faces,
and all points of the deformation stay on the open red side.

Suppose the facet counts are $a,b>0$. Take all $b$ blue vertices of
one facet. Their link in the boundary is an $(a-1)$-sphere consisting
entirely of red faces, since no facet has more than $b$ blue vertices.
But the entire red subcomplex has dimension $a-1$. Thus a nonzero
top cycle of the link over $\mathbf F_2$ stays a nonzero reduced
homology class in that subcomplex, which is impossible.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:equifacetted}]
The square occurs on a cube, and the triangular prism on the
four-dimensional product of two triangles. The impossibility for
$q=1$, $p\ge3$ is \cite[Theorem 1.4(viii)]{CPS}.

Suppose $q\ge2$. Apply Theorem~\ref{thm:lift2} and color the vertices
of its simplicial polytope by the two sides of the hyperplane.
On every facet the unordered counts are $p+1,q+1$. If $p=q$ the
ordered counts are constant. If $p\ge q+2$ the ordered counts must
again be constant, since moving across a ridge changes each count by
at most one and the facet adjacency graph is connected. Both cases
contradict Lemma~\ref{lem:constant}. Thus $p=q+1$ is necessary.

We construct centrally symmetric examples for $p=k$, $q=k-1$,
$k\ge2$. Put $D=2k+1$, $M=4D^2$ and set
\[
 T=\co\{v/w_v:v\in\{-1,1\}^D\},\qquad
                          w_v=M-\Big(\sum_i v_i\Big)^2.
\]
Its facets are the rescaled maximal chains on individual cube facets
in the coordinate order $-1<1$. To verify this, fix a coordinate
$v_j=\epsilon$. On this cube facet the denominator is a strictly
concave quadratic in the number of plus signs. Along a chosen chain,
its increments are strictly decreasing. Define a linear form $u$
whose coefficient at each changing coordinate is half the corresponding
increment, choosing its remaining coefficient for equality $u(v)=w_v$
at the start of the chain. Equality then holds throughout the chain.
For any fixed number of plus signs on the changing coordinates the
unique maximizing choice for $u$ is the prefix of that length.
Thus $u(v)\le w_v$ on the cube facet with equality only on the chain.

On the opposite cube facet the fixed coordinate contributes at
most $-M+3D^2$ while all changing coordinates together contribute
at most $2D^2$, since every increment has absolute value at most $4D$. The sum is at most $-M+5D^2=D^2$, while every $w_v$ is at least
$M-D^2=3D^2$. Thus the remaining inequalities are strict. Each rescaled
chain gives a simplex facet by linear independence. These facets
exhaust the boundary since the chains triangulate the cube facets
by sorting coordinates and rescaling preserves their radial cones.

Section $T$ by $\sum_i x_i=0$. The origin is interior and no vertex
is on this hyperplane. On a chain with one fixed minus sign, the
total number of plus signs ranges from zero to $2k$. On a chain with
one fixed plus sign, it ranges from one to $2k+1$. Thus each facet has
$k$ vertices on one side and $k+1$ on the other. Its section has face
type $\Delta_{k-1}\pr\Delta_k$, since the crossed faces of a simplex
are exactly the choices of nonempty subsets on both sides. This
proves existence in every asserted case.
\end{proof}

The next statement gives a second proof of nonexistence for $q\ge2$, without
the lift.

\begin{proposition}\label{prop:volume}
Let $P$ satisfy the two conditions of Section~\ref{sec:coordinates} with $r=2$.
Then the ordered pair $(p_{1,F},p_{2,F})$ is not the same for all facets $F$.
\end{proposition}

\begin{proof}
Put the origin in the interior of $P$. Let $a_v,b_v\in\R^d$ be the spatial
components of the two potentials whose sum is $Y_v$ in \eqref{eq:decomp}, so that $a_v+b_v=\rho_v v$.
Triangulate the boundary of $P$ without new vertices, for example by pulling the vertices in
a fixed order, and extend $a$ and $b$ affinely over each simplex. The map $y=a+b$ sends a simplex
with vertices $v$ to the simplex with vertices $\rho_v v$, which spans the
same cone from the origin. Hence $y$ maps the boundary homeomorphically onto the
boundary of a star-shaped body $K$. With the outward orientation, Stokes' theorem gives
\[
      \int_{\partial P}y_1\,dy_2\wedge\cdots\wedge dy_d=\operatorname{vol}K>0 .
\]

Suppose that all facets have the same ordered pair $(p,q)$, where $p,q\ge1$ and $p+q=d-1$.
On each simplex $a$ takes at most $p+1$ values at the vertices and $b$ at most $q+1$. Hence
a product of $p+1$ of the forms $da_k$ vanishes there, as does a product of $q+1$ of the
forms $db_k$. In the expansion of the integrand only the terms
$a_1\,da_S\wedge db_{S'}$ and $b_1\,da_S\wedge db_{S'}$ survive, up to sign, where $S\cup S'$
is a partition of $\{2,\dots,d\}$ with $|S|=p$ and $|S'|=q$. For $m\in S'$ we have
\[
 d\bigl(a_1b_m\,da_S\wedge db_{S'\setminus m}\bigr)
   =b_m\,da_1\wedge da_S\wedge db_{S'\setminus m}\ \pm\ a_1\,da_S\wedge db_{S'} ,
\]
and the first term on the right is zero because it contains $p+1$ differentials of $a$.
The terms with $b_1$ are treated in the same way, using an element of $S$. So the integrand is $d\eta$ on every
simplex, where $\eta$ is given by one and the same expression in $a,b,da,db$. Its restrictions to a
common face of two simplices agree. Each $(d-2)$-simplex of the triangulation lies in two
$(d-1)$-simplices, with opposite induced orientations, so the integral is zero. This is
a contradiction.
\end{proof}

If all facets of $P$ are $\Delta_p\pr\Delta_q$ with $p\ge q\ge2$ and $p\ne q+1$, the scales exist by
Lemma~\ref{lem:scales} and the ordered pair is constant, as shown above. So
Proposition~\ref{prop:volume} excludes these types.

In particular, for $k\ge3$ the polytopes with common facet type
$\Delta_{k-1}\pr\Delta_k$ are exactly the sections just described
in terms of the two sign counts, allowing arbitrary simplicial
$(2k+1)$-polytopes with that cut. The specific deformed cube gives
one family of realizations. For $k=2$ Corollary~\ref{cor:criterion}
gives the test for a given realization. For instance the triangular
prism examples of \cite[Corollary 3.10]{CPS} have vertices
$(\psi(v)x,v)$ for triangle vertices $x$ and triangulation vertices
$v$ in a polygon. Here $\psi$ is their positive piecewise affine
height. The scales $1/\psi(v)$ give
$(x,v/\psi(v),1/\psi(v))$ and satisfy \eqref{eq:parallel}, since each
quadrilateral uses two vertices of the triangle and two of the base.
The criterion is also preserved by a connected sum along a common
product facet. Each projectivity used for the gluing carries scaled
columns to scaled columns, and local uniqueness allows the two systems
to agree on the common facet. All remaining quadrilaterals are
inherited. We do not know a polytope whose facets are products of two
positive-dimensional simplices for which the scales fail to exist.

\section{Counting faces under an involution}\label{sec:trace}
For $j\ge1$ put $C_j=(4/3)^j-(1/3)^j$. We will use a weighted
count of faces of the section fixed pointwise by an involution.

\begin{proposition}\label{prop:trace}
Let $T$ be a simplicial $D$-polytope with a linear involution and
the origin in its interior. Suppose the fixed subspace has dimension
$s$. Let $K$ denote the boundary complex of the section by that
subspace, taking $K=\{\varnothing\}$ when $s=0$. The section is
simplicial and its vertices are the barycenters of certain vertex
orbits of sizes $m_i\in\{1,2\}$. We have
\[
 N(T)\ \ge\
 3^{D-s}\sum_{G\in K}\prod_{i\in G}\frac1{2^{m_i}-1}
 \ \ge\ 3^{D-s}C_{s+1}.
\]
\end{proposition}

\begin{proof}
Each invariant boundary simplex meets the fixed space in the simplex
on the barycenters of its vertex orbits. These barycenters are
affinely independent by disjointness of the supports. Conversely,
the smallest containing face of a relative interior point of any
proper section face is invariant. Its intersection with the fixed
space recovers the given face, since the point lies in the relative
interior of both. This identifies $K$ with the invariant boundary
simplices, including the empty face.

We recall the face ring argument of Stanley \cite[\S\S2--3]{Stanley}.
Use the real polynomial ring on the vertices of $T$ modulo monomials
whose support is not a boundary face. The $D$ coordinate forms
$\sum_v v_j x_v$ are a homogeneous system of parameters since on each
facet the vertex columns are independent. Indeed their common zero
on the union of the coordinate spaces of the facets is just the origin.
This face ring is Cohen--Macaulay because the boundary is a sphere,
so the parameters form a regular sequence. Their span is invariant.
Use an eigenbasis as the sequence of parameters.

On quotient by a parameter of eigenvalue $\epsilon$ the graded trace
series is multiplied by $1-\epsilon t$, by the exact sequence for
multiplication. In the original ring the monomial basis is permuted.
Fixed monomials have invariant support and equal exponents throughout
each orbit. Thus the trace polynomial after reduction is
\[
      (1-t)^s(1+t)^{D-s}
              \sum_{G\in K}\prod_{i\in G}\frac{t^{m_i}}{1-t^{m_i}}.
\]
The same computation with the identity in place of the involution gives the Hilbert series
of the quotient, $(1-t)^D\sum_F(t/(1-t))^{|F|}$, where $F$ runs over the boundary faces of $T$
including the empty one. In each degree the dimension is at least the trace, so the inequality
persists at $t=\frac12$. There the Hilbert series is $2^{-D}$ times the number of these faces, which
is $N(T)$ since the empty face replaces $T$ itself. The trace polynomial is
$2^{-D}3^{D-s}\sum_{G\in K}\prod_{i\in G}1/(2^{m_i}-1)$. This is the first inequality.

Finally every vertex weight is at least $1/3$, and $K$ has at least
the face numbers of the boundary of an $s$-simplex. For $s>0$ fix
a facet of $K$. Each proper subset of this facet can be extended
by one vertex outside the facet by taking a ridge containing the
subset and then the other facet at that ridge. The resulting faces
are distinguished by intersection with the original facet. Together
with all its subsets this gives the comparison, valid also for
$s=1$. The boundary of the simplex with weights $1/3$ contributes
$C_{s+1}$ by the binomial theorem. The case $s=0$ is immediate.
\end{proof}

\begin{theorem}\label{thm:many}
Suppose $P$ is centrally symmetric and satisfies the two conditions
in Section~\ref{sec:coordinates}, with inversion permuting the colors.
Then $N(P)>3^d$.
\end{theorem}

\begin{proof}
Take the lift $T$ of Theorem~\ref{thm:liftr}, putting a fixed interior
point at the origin. We have $D=d+r-1$ and $s\le r-1$. Hence
\[
                N(T)\ge3^{D-s}C_{s+1}\ge3^d C_r,
\]
since $C_{j+1}\le3C_j$ for $j\ge1$.

Call a simplex mixed if it uses every color. Distribute one unit of
weight from each nonempty boundary simplex to mixed simplices. Choose
a containing facet, and for each missing color append any nonempty
subset of its vertices of that color. Divide weight equally among all
these extensions, taking the original simplex if already mixed. For
$k$ missing colors there are at least $3^k$ extensions, since each
color occurs at least twice in each facet. At a receiving simplex
the original color set determines at most one source, namely the
restriction to those colors. The total weight received is at most
\[
                  \sum_{k=0}^{r-1}\binom rk3^{-k}=C_r.
\]
There are $N(P)-1$ mixed simplices. Thus
$C_r(N(P)-1)\ge N(T)-1\ge C_r3^d-1$.
Since $C_r>1$ for $r\ge2$, the assertion follows.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:kalai}]
For two factors Lemmas~\ref{lem:color} and~\ref{lem:scales} apply,
and the coloring is unique up to exchange so that inversion permutes
it. Here $N(T)\ge C_2 3^d=5\cdot3^{d-1}$. Each color occurs at least
three times in each facet. Thus every monochromatic simplex has at
least seven extensions in the distribution above. The weight received
is at most $1+2/7=9/7$, so $N(P)-1\ge\frac79(5\cdot3^{d-1}-1)$, which says that
$N(P)\ge35\cdot3^{d-3}+\frac29$. Since $N(P)$ is an integer, the bound follows. Polarity preserves
$N$ since it exchanges the empty and whole faces.
\end{proof}

\section{Sections meeting every open facet}\label{sec:sections}
The preceding count uses color classes. A different estimate applies
to general sections, including those passing through vertices.

\begin{theorem}\label{thm:section}
Let $T$ be a simplicial $(d+k)$-polytope, $d,k\ge1$, and $L$ an
affine subspace of codimension $k$ meeting the interior of $T$ and
the relative interior of every facet. For $P=T\cap L$,
\begin{equation}\label{eq:section}
                         N(T)-1\le3^k(N(P)-1).
\end{equation}
Consequently if $T$ is centrally symmetric, then $N(P)>3^d$ even
when $L$ is not central.
\end{theorem}

\begin{proof}
Give each vertex its image under an affine map to $\R^k$ with zero
set $L$. In this section a nonempty boundary simplex is called mixed
if zero is in the relative interior of the convex hull of its labels.
This is equivalent to meeting $L$ in relative interior, since affine
maps preserve relative interiors onto their images. As before, the
mixed simplices correspond bijectively to the nonempty proper faces
of $P$ by taking sections and recovering the smallest containing face.

Assign each nonempty boundary simplex $F$ to one inclusion-minimal
mixed simplex $H$ containing it, possible by the facet hypothesis.
Fix $H$ with $m$ vertices, label matrix $A$ and label rank $u\le k$.
Then the cone
\[
                 B=\{x\in\R^m:x\ge0,\ Ax=0\}
\]
contains a strictly positive vector, so has dimension $m-u$.
Its nonzero elements have precisely the mixed supports in $H$.

For each facet of $B$ take the block of coordinates vanishing
identically on it. Each block is nonempty because a facet must be
defined by some coordinate inequality, and the blocks are disjoint.
Indeed a coordinate vanishing throughout a facet cuts out exactly
that facet, since it cuts out a proper face. For a ray $B$, include
its facet $\{0\}$. A simplex $F$ assigned to $H$ meets every block.
Otherwise the support of a relative interior point of the corresponding
facet would be a smaller mixed extension of $F$. For the facet
$\{0\}$ the claim follows simply from $F\ne\varnothing$.

If there are $\ell$ blocks, of sizes $b_j$, this gives at most
\[
         2^{m-\sum_j b_j}\prod_{j=1}^{\ell}(2^{b_j}-1)
                       \le 3^{m-\ell}\le 3^u
\]
choices of $F$. We used $2^b-1\le 3^{b-1}$ for $b\ge1$ and the fact
that a pointed cone has at least its dimension in facets.
Summing proves \eqref{eq:section}. With central symmetry,
$N(T)\ge3^{d+k}$ by Proposition~\ref{prop:trace} at $s=0$,
so $N(P)\ge3^d+1-3^{-k}$.
\end{proof}

The proof up to \eqref{eq:section} uses only a finite simplicial
complex with vector labels for which every maximal simplex is mixed,
counting nonempty simplices and the mixed ones among them.

\begin{proposition}\label{prop:transverse}
In Theorem~\ref{thm:section} suppose further that each mixed
simplex drops dimension by $k$ on sectioning. Then
\[
       N(T)-1\le2^k(N(P)-1)+(2^k-1)f_0(P),
\]
where $f_0$ counts vertices. In particular for $k\ge2$ the bound
$N(T)\le 2^{k+1}N(P)$ holds.
\end{proposition}
\begin{proof}
Again fix a mixed simplex $H$. Every minimal subset of its vertices
whose label hull contains zero is affinely independent in label
space, with zero in the relative interior of the label hull.
Indeed a positive convex representation on a dependent support can
be perturbed to drop a vertex. The section of the corresponding
simplex is one point, so such a subset has size $k+1$ by hypothesis.

Every vertex of $H\setminus F$ must occur in every such subset.
Otherwise deleting it still leaves a label hull containing zero in
its interior in $\R^k$, contrary to minimality of $H$ over $F$.
When $|H|=k+1$ there are at most $2^{k+1}-1$ possible nonempty
sources. These $H$ correspond to the vertices of $P$. When
$|H|>k+1$, choose a vertex outside one minimal subset. There is a
convex representation of zero giving that vertex positive weight.
Maximize its weight and take an extreme solution. Its support is
affinely independent in label space by perturbation and hence gives
a different minimal subset. Thus at most $k$ vertices belong to every
minimal subset. This leaves at most $2^k$ sources in the second case,
giving the result.
\end{proof}

\section{Computer checks}
No proof depends on a program. As a test we ran four programs, in exact arithmetic, on this version
of the paper. The first computes the centrally symmetric polytopes of Theorem~\ref{thm:equifacetted}
from their coordinates for $k=2,3$ and recognizes all $240$ and $10080$ facets as
$\Delta_k\pr\Delta_{k-1}$. It checks the supporting inequalities for $k\le5$. The second confirms on random examples
that the volume in Proposition~\ref{prop:volume} vanishes for closed surfaces made of cells of one
ordered type. The third takes only the coordinates of a polytope with product facets, follows the proof
of Theorem~\ref{thm:liftr}, and compares the result with the convex hull of the lifted vertices. It did this for products
of simplices, fibre polytopes and random sections in dimensions $4$, $6$, $7$ and $8$ after random projective
maps, and found no failure. The fourth tests the inequalities of Sections~\ref{sec:trace}
and~\ref{sec:sections} on random examples. The programs are at
\url{https://github.com/macklpgr/product-facets}.

\section*{Contributions and use of AI}
The mathematics was found and written by AI systems run by Mack Grenfell. GPT-6.3 Astra in Codex found
the theorems and proofs and wrote the draft. Claude Opus 5.6 re-read the proofs, edited the text, shortened the proof
of Proposition~\ref{prop:trace}, wrote out Proposition~\ref{prop:volume} from a sketch in the draft's
notes, and wrote the programs. No person has checked the proofs, and the paper has not
been peer reviewed. Nothing here has been verified in a proof assistant.


\begin{thebibliography}{9}\raggedright
\bibitem{CPS} F.~Castillo, G.~Pineda-Villavicencio and J.~A.~Samper.
Equifacetted polytopes whose facets are products of simplices:
The simplicial prism case. Preprint (2026).
\href{https://arxiv.org/abs/2610.32035v1}{arXiv:2610.32035v1}.

\bibitem{Five} J.~A.~De~Loera, E.~Fang, S.~Guo, J.~Lu, S.~Morales, Y.~Yao and H.~Zheng.
A short certified proof of Kalai's $3^d$ conjecture in dimension five. Preprint (2026).
\href{https://arxiv.org/abs/2612.32282}{arXiv:2612.32282}.

\bibitem{Kalai} G.~Kalai.
The number of faces of centrally-symmetric polytopes.
\emph{Graphs and Combinatorics} \textbf{5} (1989), 389--391.
\dto{10.1007/BF01788696}.

\bibitem{PS} M.~A.~Perles and G.~C.~Shephard.
Facets and nonfacets of convex polytopes.
\emph{Acta Mathematica} \textbf{119} (1967), 113--145.
\dto{10.1007/BF02392080}.

\bibitem{SWZ} R.~Sanyal, A.~Werner and G.~M.~Ziegler.
On Kalai's conjectures concerning centrally symmetric polytopes.
\emph{Discrete \& Computational Geometry} \textbf{41} (2009), 183--198.
\href{https://arxiv.org/abs/0708.3661}{arXiv:0708.3661}.

\bibitem{Stanley} R.~P.~Stanley.
On the number of faces of centrally-symmetric simplicial polytopes.
\emph{Graphs and Combinatorics} \textbf{3} (1987), 55--66.
\dto{10.1007/BF01788529}.
\end{thebibliography}
\end{document}